\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=14pt,headsep=12pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,fancyhdr,xcolor}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Two-sparse prefix Beck-Fiala},bookmarksnumbered=true,pdfauthor={Siyue Liu and Victor Reis}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}

\definecolor{teal}{gray}{.12}
\definecolor{navy}{gray}{.22}

\begin{document}
\setlength{\abovedisplayskip}{8pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{8pt plus 1pt minus 1pt}
\thispagestyle{plain}
\begin{center}
{\LARGE Two-sparse prefix Beck--Fiala\par}
\vspace{8pt}
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Siyue Liu\footnote{Tepper School of Business, Carnegie Mellon University.
  \href{mailto:siyueliu@andrew.cmu.edu}{\texttt{siyueliu@andrew.cmu.edu}}}%
\qquad Victor Reis\footnote{Microsoft Research, Redmond.
  \href{mailto:victorol@microsoft.com}{\texttt{victorol@microsoft.com}}}\par}
\end{center}
\setcounter{footnote}{0}

\begin{abstract}
We prove that every ordered sequence of two-sparse vectors with entries
in $[-1,1]$ admits a signing for which all signed prefix sums have
maximum norm bounded by an absolute constant. This proves a 2022 conjecture of Bansal, Rohwedder and Svensson. We first
treat weighted edge orientations, where each vector adds and subtracts
the same amount at its two endpoints. We then generalize the proof to
allow the two entries to have arbitrary magnitudes and signs. Finally,
we show that even for weighted edge orientations, the prefix discrepancy
can be greater than 2, disproving a 2023 conjecture of the second author. \\

\textbf{AI disclosure:} The main result was generated by Astra 6.3 after a series of conversations brought the prefix discrepancy bound down to $O(\log \log n)$, $O(\log^*n)$ and finally $O(1)$. The lower bound was generated by GPT-6 Pro in October 2026.
\end{abstract}

\section{Introduction}\label{sec:introduction}
The \emph{prefix Beck--Fiala conjecture} asks, given
$a_1,\ldots,a_n\in\R^m$ with $\norm{a_i}_1\le1$,
whether their \emph{prefix~discrepancy}
\[
       \min_{\varepsilon\in\{-1,1\}^n}\;
       \max_{t \in [n]}\left\|\sum_{i=1}^t\varepsilon_i a_i\right\|_\infty
\]
can be bounded by a universal constant.

For the final sum alone, Beck and Fiala~\cite{BF} proved that a bound
of two always suffices. For all prefixes, Banaszczyk~\cite{Ban} proved
an $O(\sqrt{\log n})$ bound. Bansal, Rohwedder and
Svensson~\cite[Conjecture~3]{BRS} conjectured an $O(1)$ upper bound. This was recently disproved by Cookson and
Shah~\cite[Theorem~1]{CS}, who constructed a sequence of $n$ vectors with bounded $\ell_1$ norm and prefix discrepancy at least $\Omega((\log \log n)^\gamma)$ for some constant $\gamma > 0$.

 Does a constant suffice if every vector is \emph{two-sparse},
meaning that it has at most two nonzero entries? Bansal, Rohwedder and
Svensson~\cite[Conjecture~4]{BRS} also conjectured that it does. Our main
theorem proves this conjecture.

\begin{theorem}[Two-sparse prefix Beck--Fiala]\label{thm:main}
There exists a universal constant $C$ so that the following holds: for any two-sparse $a_1,\ldots,a_n\in[-1,1]^m$, there are signs
$\varepsilon_1,\ldots,\varepsilon_n\in\{\pm1\}$ so that
\begin{equation}\label{eq:main}
        \max_{t \in [n]}\left\|\sum_{i=1}^t\varepsilon_i a_i\right\|_\infty\le C.
\end{equation}
\end{theorem}

The proof starts with a graph. Its vertices are the rows, and edge
$i$ joins $u_i$ and $v_i$. Orienting an edge of weight $w_i$ adds
$w_i$ at its head and subtracts $w_i$ at its tail. Write $e_v$ for
the unit vector at $v$.

\begin{theorem}[Two-sparse prefix Beck--Fiala with equal weights]\label{thm:equal}
Let $a_i=w_i(e_{u_i}-e_{v_i})$ with $0\le w_i\le1$. There are signs
satisfying \eqref{eq:main} for a universal constant $C$.
\end{theorem}

When $w_i=1$ for all $i$, a folklore argument shows that the prefix discrepancy is at most one: pair consecutive edges at each vertex, first with second, third with fourth, and so on.
These pairings decompose the edges of the graph into trails and cycles. Orient each
consistently. At each vertex every complete pair cancels and each prefix
leaves at most one edge unpaired.

\newpage
\noindent How small can the constant in Theorem~\ref{thm:equal} be?
In his thesis, the second author~\cite[Theorem~144]{Rei23} found a construction with prefix discrepancy at least
$2-2/(k+2)$. We show that in fact the prefix discrepancy can be greater than 2.

\begin{theorem}[Weighted edge orientations above two]\label{thm:lower}
There is an ordered multigraph with edge weights in $[0,1]$ such that
every orientation has a prefix in which some vertex has load of
absolute value greater than 2. \end{theorem}

The second author~\cite[Conjecture~16]{Rei23} conjectured that
$\operatorname{wdisc}(A)<2\operatorname{herdisc}(A)$ for every matrix $A$.
Here $\operatorname{wdisc}(A)$ is the largest value of
$\min_{\varepsilon\in\{-1,1\}^n}\|AW\varepsilon\|_\infty$ over diagonal
matrices $W$ with entries in $[0,1]$. Restricting the diagonal entries
to $\{0,1\}$ gives $\operatorname{herdisc}(A)$.

For the graph in Theorem~\ref{thm:lower}, let $A$ have one row per
vertex and prefix, with $A_{(v,t),i}=(e_{u_i}-e_{v_i})_v$ for $i\le t$
and zero otherwise. The pairing argument after Theorem~\ref{thm:equal}
gives $\operatorname{herdisc}(A)=1$, with equality attained by a single
edge. The weights in Theorem~\ref{thm:lower} give
$\operatorname{wdisc}(A)>2$, disproving the conjecture.
Section~\ref{sec:lower} gives the construction independently of the upper bounds.

\subsection{Related work}\label{sec:related}

\step{The role of sparsity}
For every power of two $s$ and every $\delta>0$, Cookson and
Shah~\cite[Theorem~1]{CS} construct vectors of $\ell_1$ norm at most
one with at most $s$ nonzero entries each for which every signing has
a prefix of maximum norm at least $(1-\delta)s$. As a function
of the number of vectors, their lower bound is
$\Omega((\log\log n)^\gamma)$ with $\gamma\approx0.197$
\cite[Corollary~1]{CS}. Thus any bound depending only on sparsity
must grow at least linearly in $s$.

For two-sparse columns with entries in $\{0,1\}$, the two-permutation
argument gives a bound of one. Bansal, Rohwedder and
Svensson~\cite[\S1.1]{BRS} credit Singla with extending the constant
bound to entries in $\{-1,0,1\}$. With arbitrary weights, even the
equal-weight case poses a new difficulty. At a single vertex, the contributions
$1,-1/2,1,-1/2,\ldots$ alternate in sign but add up to $k/2$ after
$2k$ steps.

\step{The order of the columns}
Garg, Liu, Ravi, Reis and Singh~\cite[Theorem~3.1]{flow} prove a
prefix bound $D=O((\log\log n)^5/(\log\log\log n)^2)$ for two
independently weighted permutations. This gives $4D$ for two-sparse
columns with arbitrary row orders. Put each column's two entries in
separate lists, padding with zeros. Concatenate the ordered rows in each list.
A row prefix uses one interval per list, each costing at most $2D$.
Our constant bound uses a common order.

\step{Online edge orientations}
In the online version of Theorem~\ref{thm:equal}, each edge must be
oriented as soon as it arrives. For unit weights, Lei~\cite[Theorem~1.2]{Lei}
gave a randomized algorithm that achieves prefix discrepancy
$O((\log n)^{1/3})$ with high probability for every sequence of $n$
edges fixed in advance. A simple extension of Lei's proof gives the
same bound for arbitrary weights in $[0,1]$. This is tight even for
unit weights, by the lower bound of Ajtai et al.~\cite[\S3.2]{AAN}.

\step{Flow time scheduling}
Bansal, Rohwedder and Svensson~\cite{BRS} singled out sparsity two
because it suffices for a scheduling application. A job $j$ released
at time $r_j$ and completed at time $C_j$ has \emph{flow time}
$F_j=C_j-r_j$. On unrelated machines its processing time $p_{uj}$
can depend arbitrarily on the machine $u$. A job may be interrupted
and resumed on the same machine.

\begin{corollary}[Flow time on unrelated machines]\label{cor:flow}
For $n$ jobs, let $P$ be the ratio of the largest to the smallest
positive finite processing time. The assignment LP for maximum flow time
and the time-indexed LP for total flow time have integrality gaps at
most
\[
 \begin{array}{ll}
 O(1) & \text{for maximum flow time }\max_j F_j,\\[2pt]
 O(1+\min\{\log n,\log P\}) & \text{for total flow time }\sum_j F_j.
 \end{array}
\]
\end{corollary}
\begin{proof}
Bansal, Rohwedder and Svensson~\cite[Theorem~1 and the discussion
of Conjecture~4]{BRS} bound these gaps by $O(D)$ and
$O(D(1+\min\{\log n,\log P\}))$, respectively, where $D$ is a prefix
discrepancy bound for two-sparse vectors of $\ell_1$ norm at most one.
Theorem~\ref{thm:main} gives $D=O(1)$.
\end{proof}

To see why two entries suffice, consider the half-integral assignments
in the reduction for maximum flow time~\cite[Lemma~8]{BRS}. If a job
is split equally between machines $u$ and $v$, assigning it entirely
to one of them changes the vector of assigned work by
\[
                    \pm\tfrac12(p_{uj}e_u-p_{vj}e_v).
\]
Order the jobs by release time and let $T$ bound the processing times
in use. After division by $T$, Theorem~\ref{thm:main} applies. The
jobs released in any time interval form the difference of two prefixes,
so the change in work on each machine over that interval is $O(T)$.
In restricted assignment, $p_{uj}=p_{vj}$ and Theorem~\ref{thm:equal}
already suffices.

For total flow time the reduction uses one row per machine and
processing-time class. A rearrangement of the fractional schedule
makes the same release order work within every such row
\cite[Lemmas~11 and~13]{BRS}. Each split job still contributes to
only two rows. The corollary gives polynomial-time estimates of the
optimal values via the relaxations. Constructing schedules with these
guarantees via this reduction would require an efficient signing
algorithm. Our proof is existential.

\subsection{Proof overview for equal weights}\label{sec:intro}
Orient two edges of weight $1/2$ from $A$ to $B$ and from $A$ to
$C$. The loads are now $x_A=-1$ and $x_B=x_C=1/2$. If the next
hundred edges all join $B$ to $C$, their average stays at $1/2$
however we orient these edges. More generally, when we pass to a
stretch of edges on fewer vertices, the mean on those that remain
can rise. Many small increases along nested stretches could add up.

Imagine we could send real amounts along the edges. Sending
$\delta$ less on each of the first two edges would lower the mean
on $B,C$ by $\delta$ for the next hundred edges. We could return
the extra load at $A$ when an edge next meets it. We must decide
how much to leave at a vertex \emph{before} it disappears.

We use two adjustments. The first brings the endpoint loads closer
together. Section~\ref{sec:vector} takes this rule from Nikolov's
Gaussian walk and organizes connected blocks of edges into a forest.
Following an edge up the forest tells us which changes of mean
contribute to the loads at its endpoints.

The second adjustment controls these changes. In
Section~\ref{sec:equal} we count time separately at each vertex,
advancing its clock only when it appears. When many gaps in these
appearances are close together, we test sums of their contributions.
For the remaining gaps we can spread the transfers over many steps.
To stop earlier errors from accumulating we also spread part of
each vertex's load over the others. We allow each load to exceed
a common bound by an error of bounded $\ell_4$ norm. Spreading
such an error evenly over $r$ vertices costs only $O(r^{-1/4})$
per vertex, which sums along a path.

Finally, give each edge a real input $f_i$. In a suitable order
both adjustments on an edge depend only on earlier inputs.
Appendix~\ref{sec:cover} lets us choose the inputs so that each
adjusted coefficient is an odd integer of magnitude less than three.
It must be a sign.

\newpage
\subsection{Proof overview for the general theorem}\label{sec:overview-independent}

The column $(1,-1/2)$ does not preserve the sum of the two loads.
Multiplying the second row by two fixes this column, but the next
column might be $(1,-1)$. It would then require a different multiplier.
Can we change units from one step to the next and still use the
equal-weight proof?

There are two ways to pay for a change in the ratio of the weights.
We can keep the same units and set aside part of the larger entry.
For example,
\[
                  (1,-1/2)=(1/2,-1/2)+(1/2,0).
\]
This leaves a remainder on one row. Or we can change units to make
the two entries agree in magnitude. Then we have to account for
the change of units itself. Even the increments $1,-1,1,-1,\ldots$
have unbounded partial sums if we double just the positive increments.

We will allow both kinds of error. In the new units, keep the
smaller magnitude at both ends of each edge and apply the equal-weight
construction. We keep the coefficients real so that we can still make
one small correction to each of them before rounding.

\step{When we can correct an error}
The correction on edge $i$ has to be chosen before we know the input
$f_i$. We therefore delay the whole load. At each vertex, start
a new block whenever the accumulated cost of changes of units and
remainders reaches a fixed threshold. The equal-weight bound controls
the matched part within a block, and one rounding test controls the
remainder. We can then account for the entire load of the block a
little at a time during the \emph{next} block. At any cut only the
last two blocks can have any load left to account for.

\step{How much we can correct}
Suppose we know that the error at one endpoint lies between $-2$
and $2$, and we want to reduce this bound to $1.9$. We can transfer
one twentieth of the actual error along the edge, whatever its sign.
The change at the other endpoint is also easy to bound. For the
column $(1,-1/2)$ it is at most $0.05$.

It therefore suffices to plan how the \emph{bounds} on the errors
will change. The key is to weight the cost at each vertex and time
by the very scale we used to match the weights. The cost of changing
units is then bounded by a constant times the difference between
consecutive scales. The cost of a remainder is a small multiple of
the difference between the two scaled weights on its edge.

Each difference tells us which way to transfer the bounds to cover
that cost in the weighted sum. To cover the cost at every vertex
and time, we also raise the scale wherever too much cost remains.
Section~\ref{sec:scale} uses a fixed point to make these choices
simultaneously.

Throughout, $A\lesssim B$ means $A\le CB$ for an absolute constant
$C$. A subscript indicates an allowed dependence. We write
$\poly(x)$ for a fixed polynomial bound in $x$.

\clearpage
\section{Vector discrepancy}\label{sec:vector}

Our first adjustment brings the loads at the ends of an edge closer
together. It comes from a walk that replaces each sign by a unit
vector. We then organize the edges into blocks and control how the
mean load changes as we pass to smaller blocks.

\subsection{Nikolov's Gaussian walk}
We follow Bansal and Nikolov~\cite[Theorem~10.2, pp.~156--158]{BN},
who credit the walk and its vector coloring to Nikolov on p.~163.

\begin{theorem}[Nikolov's Gaussian walk, {\cite[Theorem~10.2]{BN}}]\label{thm:gw}
Fix $a_1,\ldots,a_n\in\R^m$ with $\norm{a_i}_2\le1$. For independent
standard Gaussians $g_1,\ldots,g_n$, start at $p_0=0$ and put
\[
 u_i=\ip{a_i}{p_{i-1}},\qquad
 c_i=-u_i+\sqrt{1-\E u_i^2}\,g_i,\qquad
 p_i=p_{i-1}+c_i a_i .
\]
The walk is well defined. The $c_i$ are jointly centered Gaussian
with $\E c_i^2=1$, and $\E[p_i p_i^\top]\preceq I_m$ for every $i$.
\end{theorem}
\begin{proof}
Write $\Sigma_i=\E[p_i p_i^\top]$. Initially $\Sigma_0=0$.
If $\Sigma_{i-1}\preceq I_m$, then
$\E u_i^2=a_i^\top\Sigma_{i-1}a_i\le1$. Thus $c_i$ is a linear form
in the Gaussians, of variance one by independence. With
$M_i=I_m-a_i a_i^\top$, independence also gives
\[
 \Sigma_i=M_i\Sigma_{i-1}M_i+(1-\E u_i^2)a_i a_i^\top
 \preceq M_i^2+a_i a_i^\top
 =I_m-(1-\norm{a_i}_2^2)a_i a_i^\top\preceq I_m .\qedhere
\]
\end{proof}

Writing $c_i=\ip{v_i}{g}$ gives unit vectors $v_i$ supported on the
first $i$ coordinates. This \emph{vector coloring} has prefix vector
discrepancy at most one~\cite[Theorem~10.4]{BN}, since for each row
$k$ and prefix $t$,
$\|\sum_{i\le t}a_i(k)v_i\|_2^2=\E p_t(k)^2\le1$.
We will keep the averaging in the walk and choose the fresh inputs
ourselves.

\subsection{Averaging at the endpoints of an edge}\label{sec:adjust}
From now on $u_i,v_i$ denote distinct vertices and
$a_i=w_i(e_{u_i}-e_{v_i})$ with $1/2\le w_i\le1$.
Section~\ref{sec:equal} reduces the equal-weight case to this range.
For real inputs $f_1,\ldots,f_n$ and $0<\tau\le1/4$, start with
$X_0=0$ and define the \emph{base load} $X_i=F_i f$ by
\begin{equation}\label{eq:walk}
 (Lf)_i=-\tau\ip{a_i}{X_{i-1}},\qquad
 X_i=X_{i-1}+\big(f_i+(Lf)_i\big)a_i
     =(I-\tau a_i a_i^\top)X_{i-1}+f_i a_i .
\end{equation}
Thus $L$ is strictly lower triangular. Before adding $f_i a_i$ we
move a fraction $\tau w_i^2$ of the difference between the endpoint
loads from the larger to the smaller.

\begin{lemma}[Base load]\label{lem:op}
For every $i$, $\norm{F_i}_{2\to2}\le1/\sqrt\tau$. Every row and
column of $L$ has Euclidean norm at most $\sqrt{2\tau}$.
\end{lemma}
\begin{proof}
Put $M_i=I-\tau a_i a_i^\top$. Since $F_{i-1}e_i=0$, the same
induction as in Theorem~\ref{thm:gw} gives
\[
 F_iF_i^\top=M_i F_{i-1}F_{i-1}^\top M_i+a_i a_i^\top
 \preceq \tau^{-1}M_i^2+a_i a_i^\top\preceq \tau^{-1}I ,
\]
using $\tau\norm{a_i}_2^2\le1$. Row $i$ of $L$ is
$-\tau a_i^\top F_{i-1}$, giving the row bound.
For column $j$ take $f=e_j$. The load starts at $X_j=a_j$, and at
each later step its squared norm decreases by
$(2/\tau-\norm{a_i}_2^2)L_{ij}^2\ge L_{ij}^2/\tau$.
Thus $\sum_iL_{ij}^2\le\tau\norm{a_j}_2^2\le2\tau$.
\end{proof}

\subsection{Choosing the inputs}\label{sec:tests}
An adjustment on edge $i$ is \emph{predictable} if it depends only
on the fixed list and $f_{<i}=(f_1,\ldots,f_{i-1})$. For example,
$(Lf)_i$ is predictable. We will add a second predictable adjustment
and use the following lemma to round the resulting coefficients.

We call linear forms in $f$ \emph{tests}. Arrange them in matrices
$T_s$ indexed by integers $s\ge2$, only finitely many nonempty.
The family is \emph{admissible} if each row has Euclidean norm at
most one and each column of $T_s$ has Euclidean norm at most $s$.

\begin{lemma}[Triangular rounding]\label{lem:round}
For any admissible family and any functions $\xi_i:\R^{i-1}\to\R$
there is an input $f$ with $f_i\in\xi_i(f_{<i})+2\Z$ for every $i$
and, for an absolute constant $A_0$,
\begin{equation}\label{eq:round}
 \norm f_\infty\le5/2,\qquad
 \norm{T_s f}_\infty\le A_0\sqrt{\log s}\qquad(s\ge2).
\end{equation}
\end{lemma}

Appendix~\ref{sec:cover} proves the lemma. Call an input satisfying
the bounds in \eqref{eq:round} \emph{admissible} for the tests.
If the total predictable adjustment $b_i$ has magnitude less than
$1/2$ on every admissible input, take $\xi_i=1-b_i$. Then $f_i+b_i$
is odd and has magnitude less than three, so it is a sign.

\step{The first test}
Put $\eta=1/200$ and $T_2=L/\sqrt{2\tau}$. By Lemma~\ref{lem:op}
the row and column norms are at most one. Fix $\tau$ so small that
$\sqrt{2\tau}\,A_0\sqrt{\log 2}\le\eta/2$. Then on admissible inputs
\begin{equation}\label{eq:firsttest}
 \norm{Lf}_\infty\le\eta/2,\qquad
 |X_{i-1}(u_i)-X_{i-1}(v_i)|=\frac{|(Lf)_i|}{\tau w_i}\lesssim1 .
\end{equation}
The difference just after the edge is also bounded, by \eqref{eq:walk}.

\subsection{Testing differences on a connected set of edges}\label{sec:local}
A \emph{block} is a consecutive list of edges forming a connected
graph. We also write $U$ for the vertex set of a block $U$, and $|U|$
for its size. At a \emph{cut} between edges, including either end of
a block, write $x_v$ for the base load at $v$. A test \emph{local to
$U$} is a linear combination of differences $x_v-x_w$ with $v,w\in U$.
Each difference may be read at its own cut in $U$.

An average of $h$ loads at one cut has row norm $O(h^{-1/2})$ by
Lemma~\ref{lem:op}, since the averaging row has norm $1/\sqrt h$.
To test many differences of averages we also need a column bound.

\begin{lemma}[Local tests]\label{lem:local}
Suppose each block in a family has at most $N$ vertices and each
edge belongs to at most $\poly(N)$ blocks. In each block take at most
$\poly(N)$ local tests, each with sum of absolute coefficients at most
$\poly(N)$. The resulting matrix has Euclidean column norms at most
$\poly(N)$.
\end{lemma}
\begin{proof}
Fix $f=e_j$ and put $E_j(U)=\one_{\{j\in U\}}+\sum_{i\in U}L_{ij}^2$,
where membership refers to the edge list. Throughout $U$ the range of
its loads is $O(|U|\sqrt{E_j(U)})$. If $j\in U$, this follows since
the single input $a_j$ is followed only by contractions. Otherwise,
sort the vertices by their entry loads. For each gap $g$ between
successive values, averaging keeps the two sides at least $g$ apart
until an edge crosses between them. Connectivity forces a first such
edge $i$, where $|L_{ij}|\ge\tau g/2$. Summing over gaps bounds the
initial range, which can only decrease.

Each test in $U$ thus has squared entry in column $j$ at most
$\poly(N)E_j(U)$. Summing gives the claim since the overlap bound
and Lemma~\ref{lem:op} give $\sum_U E_j(U)\le\poly(N)(1+\sum_i L_{ij}^2)$.
\end{proof}

\newpage
\subsection{A forest of connected blocks}\label{sec:forest}
Disjoint edges commute in \eqref{eq:walk}. We may therefore use any
\emph{block order} preserving the order at each vertex. Through
Section~\ref{sec:equal} we use this order for cuts and loads.

By conservation the mean $x_U$ of the base loads on a block $U$
is constant throughout it. Nesting blocks lets us write the load
at $v$ just after an incident edge $F$ as
\[
  x_v=x_R+\sum_{U\to B}(x_B-x_U)+(x_v-x_F),
\]
summing down the path from its root $R$ to $F$. The last term is bounded by
\eqref{eq:firsttest}. We will test the changes of mean directly
when there are few children and use transfers otherwise.

\begin{lemma}[Block forest]\label{lem:forest}
In some block order we can partition the list into connected blocks
and subdivide them down to single edges. The roots are ordinary.
Each parent on $r$ vertices is either \emph{ordinary}, with $O(r)$
children, or \emph{close}, with each child missing at most
$d=r^{4/5}/4$ vertices.

Each close block $U$ has an ordinary parent in which its vertices
occur both before and after $U$. The preceding edges of the parent
already connect them. Let $P_U$ consist of the edges incident to $U$
that precede $U$ in block order. We can mark at most $|U|$ children
so that in the original order all of $P_U$ precedes all unmarked
children.

For $K_s=\exp(C_0s^{1/3})\ge s$ with $C_0$ sufficiently large,
\begin{equation}\label{eq:sizes}
 |U|\le K_{|B|}\quad\text{for each child $B$ of $U$},\qquad
 \#\{\text{blocks of size at most $s$ on a path}\}=O(s^{1/5}).
\end{equation}
\end{lemma}
\begin{proof}
Start with single edges and $t=2$. In each pass scan blocks of size
at least $t$ in order of their \emph{finish}, the largest original
index in the block. Join each block to the pending components it meets.
Output and remove the result if its size reaches
$t'=t+\lceil t^{4/5}/4\rceil$. Set unfinished components aside as
roots after the outputs. Repeat on the outputs alone with $t'$
until none remain.

Each output or unfinished root is ordinary. In an output put the
disjoint components in any order before the completing block, itself
a separate child. Keep scan order within each component. This
preserves order at each vertex since blocks meeting it stay together
until output, and outputs finish in scan order.

\step{Close blocks}
In each pending component, including an unfinished root, the blocks
intersect pairwise since their union has size less than $t'\le2t$.
Keep the first and last block at each vertex as separate children.
Group each maximal intervening run into a close child $U$ whose children
are its members. There are at most $2r$ separate blocks across the
disjoint components and at most as many runs. Each member misses
fewer than $t'-t$ vertices of $U$, hence at most $|U|^{4/5}/4$.

\step{One cut in the original order}
Cut just before the first member of the run finishes. The preceding
blocks in its component cover $U$, connect it and finish before
the cut. Since the order at each vertex is preserved, all of
$P_U$ lies before the cut.

Every member finishes after the cut. Mark those that straddle it.
By connectivity each marked member has a vertex incident to edges
on both sides of the cut. No vertex can witness two marks since
its incident edges stay in order.

\step{Growth}
Each pass increases $t^{1/5}$ by at least a constant. Only
$O(s^{1/5})$ passes start with $t\le s$, each adding at most two
levels and multiplying the maximum size by at most $t'\le2s$
since the completing block meets at most one component per vertex.
A step to a child of size $s$ can only be created when $t\le s$.
Thus \eqref{eq:sizes} follows from $(2s)^{O(s^{1/5})}\le K_s$.
\end{proof}

\newpage
\subsection{How to test the means}\label{sec:means}
At each integer scale $s\ge2$ take tests with row norms
$O(s^{-1/2})$ and column norms $\poly(K_s)$. Multiply by $c\sqrt s$
for small $c$ and use index $\lceil K_s^D\rceil$ for large fixed
$D$. These indices are distinct and leave $T_3$ free. By
\eqref{eq:round} this \emph{imposes} on each original test, for
every admissible input, the bound
\[
       O\!\left(\sqrt{\frac{\log K_s}{s}}\right)=O(s^{-1/3}).
\]
For the column bound on local tests in blocks of size at most
$K_s$, it suffices to
bound the number per block and the sum of absolute coefficients
per test by $\poly(K_s)$. Each edge lies on one path, so
\eqref{eq:sizes} gives the overlap bound for Lemma~\ref{lem:local}.

\begin{lemma}[Means and endpoints]\label{lem:base}
We can impose $|x_U|\lesssim1$ at each root and
$|x_B-x_U|\lesssim |B|^{-1/3}$ at each step $U\to B$ with $U$
ordinary. Along any path these absolute changes sum to $O(1)$,
and those with $|U|>K_s$ sum to $O(s^{-1/3})$. Moreover,
\begin{equation}\label{eq:endpoints}
       |x_v-x_B|\lesssim 1
   \qquad\text{at either end of every ordinary block or leaf $B$, for $v\in B$.}
\end{equation}
\end{lemma}
\begin{proof}
Read the means of the disjoint roots of a pass just before the first.
The averaging rows are orthogonal with norms at most $1/\sqrt t$.
Composing with $F_i$ gives operator norm $O(t^{-1/2})$ by
Lemma~\ref{lem:op}, so use scale $t$.

At an ordinary parent $U$, read $x_B-x_U$ at entry to $B$.
Use scale $|B|$. These $O(|U|)$ tests are local to $U$ with
row norms $O(|B|^{-1/2})$, and $|U|\le K_{|B|}$.

By \eqref{eq:sizes}, sizes $|B|\in[h,2h)$ cost $O(h^{1/5-1/3})$
per path. Summing over doublings gives $O(1)$ overall and
$O(K_s^{-2/15})=O(s^{-1/3})$ above $K_s$. At most one step has
$|B|\le K_s<|U|$, and then $|B|>s$ by \eqref{eq:sizes}.

For \eqref{eq:endpoints} follow the first or last edge at $v$
up to $B$. All steps are ordinary since close blocks are
interior at each vertex. Sum the changes and use \eqref{eq:firsttest} at the edge.
The load at $v$ stays fixed between the edge and that end of $B$.
\end{proof}

\subsection{The gaps left by missing vertices}\label{sec:gaps}

Fix a close block $U$ on $r$ vertices with children $B_1,\ldots,B_N$,
each missing at most $d=r^{4/5}/4$ vertices. Cut $i$ precedes $B_i$
and cut $N+1$ ends $U$. A \emph{gap} $G$ at $v$ is a maximal run
of children omitting $v$. Write $i\in G$ if $B_i$ belongs to the run.

The load $x_v$ stays fixed throughout $G$. Compare it with the mean
of the child $C_G$ just before $G$, using the child just after $G$
if the gap is initial. Put
\[
                 y_G=x_{C_G}-x_v,\qquad \delta_i=x_{B_i}-x_U .
\]
Since $C_G$ is ordinary or a leaf, $|y_G|\lesssim1$ by \eqref{eq:endpoints}.
Conservation gives $r\delta_i=\sum_{v\in U\setminus B_i}(x_{B_i}-x_v)$.
Replacing $x_{B_i}$ by $x_{C_G}$ in each term costs at most
$2d\norm{\delta}_\infty$ in total. Taking the maximum gives
$(r-2d)\norm\delta_\infty\lesssim d$. Substituting back gives
\begin{equation}\label{eq:gaps}
 \norm\delta_\infty\lesssim r^{-1/5},\qquad
 r\delta_i=\sum_{G\ni i}y_G+O(r^{3/5}).
\end{equation}

\newpage
We can bound the sum in \eqref{eq:gaps} by covering gaps with
intervals of cuts, which we call \emph{windows}. Each window has
a nonnegative weight. Windows with the same endpoints are allowed.
In Section~\ref{sec:greedy} we use the weights to decide how much
load to transfer while each window is open.

\begin{lemma}[Gap sums]\label{lem:gaps}
Fix an integer $2\le k\le r$ and a family $\mathcal G$ of gaps.
Assign each gap to windows containing it, of total weight $k$.
Suppose each gap uses at most $\poly(k)$ windows and each window
receives at most $\poly(k)$ gaps. With these choices fixed in advance,
we can impose
\begin{equation}\label{eq:lists}
        \left|\sum_{G\in\mathcal G:\,i\in G}y_G\right|
            \lesssim k^{-1/3}(h_i+p_i)
\end{equation}
where $h_i$ counts the gaps of $\mathcal G$ covering $i$ and $p_i$
is the total weight of all windows covering $i$.
\end{lemma}

For example, any $\poly(r)$ gaps can share one window of weight $r$
spanning all of $U$. Taking $k=r$ gives $O(r^{2/3})$ since $h_i\le r$.
More generally, whenever $h_i\le p_i$, the bound is simply
$O(k^{-1/3}p_i)$. Thus we can give each window of weight $w$
a share $wk^{-1/3}$ while it is open.

\begin{proof}
We impose these bounds simultaneously over the forest, with
one prescribed family per block and scale, or a constant number by
stacking the tests. For each window $W$ and cut $i\in W$, let $\mathcal L$
be the list of gaps assigned to $W$ that cover $i$, and $m=|\mathcal L|$.
It suffices to bound the average
\[
             \left|\frac{1}{m+k}\sum_{G\in\mathcal L} y_G\right|
                       \lesssim k^{-1/3}.                         \tag{*}
\]
Indeed, clear the denominator, multiply by the weight of $W$ and
sum over windows covering $i$. Each gap covering $i$ is counted
with weight $k$, so the triangle inequality gives
\[
        k\left|\sum_{G\in\mathcal G:\,i\in G}y_G\right|
                \lesssim k^{-1/3}(kh_i+kp_i).
\]

\step{A local replacement}
On the path from $C_G$ to the edge at $v$ nearest the gap, take
the first block $J$ of size at most $K_k$. Then $|J|\ge k/2$.
Indeed, $|C_G|\ge3r/4$, and if $J\ne C_G$ its parent has size
greater than $K_k$, forcing $|J|>k$ by \eqref{eq:sizes}.
All steps down to $J$ are ordinary with parent size above $K_k$,
so Lemma~\ref{lem:base} gives $|x_J-x_{C_G}|\lesssim k^{-1/3}$.

\step{One test per list}
Replacing $y_G$ by $x_J-x_v$ in $(*)$ costs $O(k^{-1/3})$ in total.
For the row norm, read all $m$ distinct vertex loads at the common
cut and bound the means separately. Lemma~\ref{lem:op} gives
\[
       O\left(\frac{\sqrt m+m/\sqrt k}{m+k}\right)=O(k^{-1/2}).
\]
For the columns, read $x_v$ at the adjacent end of $J$. This is
the same load since no edge at $v$ intervenes, and $x_J-x_v$ is
local to $J$. The nearest close ancestor of $J$ is $U$,
so $J$ determines $C_G$ and supplies at most two gaps per vertex.
Thus the individual differences have column norms $\poly(K_k)$ by
Section~\ref{sec:means}. Each occurs in only $\poly(k)$ lists,
since each gap uses $\poly(k)$ windows and each window's list
changes only at gap endpoints. By convexity of the square the
averages still have column norms $\poly(K_k)$. Testing at scale
$k$ now proves $(*)$.
\end{proof}

\clearpage
\section{Two-sparse prefix Beck--Fiala with equal weights}\label{sec:equal}

Discard loops and zero columns. It suffices to treat $1/2\le w_i\le1$.
Indeed, scale the weights in $(2^{-j-1},2^{-j}]$ by $2^j$ and sign
each class separately. Each prefix restricts to a prefix in every
class, so a bound $K$ gives $\sum_{j\ge0}2^{-j}K=2K$ after rescaling.

Follow a path down the forest. At ordinary parents the changes of
base mean have bounded absolute sum by Lemma~\ref{lem:base}.
At close parents of size about $r$ we have $O(r^{1/5})$ changes of
size $O(r^{-1/5})$ by \eqref{eq:sizes} and \eqref{eq:gaps}.
This could cost a constant at every doubling. We will use a small
part of each edge to keep these changes from accumulating.

\begin{lemma}[Small adjustments for equal weights]\label{lem:equal}
For $a_i=w_i(e_{u_i}-e_{v_i})$ with $1/2\le w_i\le1$ and $u_i\ne v_i$,
there are admissible tests leaving $T_3$ unused and a matrix $B$
strictly lower triangular in the block order such that every
admissible input satisfies
\begin{equation}\label{eq:equal}
  \norm{Bf}_\infty\le\eta,\qquad
  \max_t\left\|\sum_{i\le t}\big(f_i+(Bf)_i\big)a_i\right\|_\infty\le K
\end{equation}
for an absolute $K$. The prefix bound holds in both the block order
and the original order, with each coefficient kept on its edge.
\end{lemma}

Write $B=L+T$. By \eqref{eq:firsttest} we need only make
$\norm{Tf}_\infty\le\eta/2$ for the new transfers.

\subsection{Correction profiles}\label{sec:profile}

Fix one large power of two $b$. Call a close block $U$ \emph{active}
if $r=|U|\ge b$. Write $B_1,\ldots,B_N$ for its children.
Suppose all loads equal $z$. Before a vertex disappears,
give it $z$ and charge each of the $r$ vertices $z/r$. While it
is absent the other vertices carry $z/r$ less apiece.
The difficulty is to do this gradually, using only edges at hand.

A \emph{profile} $\phi_v(i)$ tells us how much to give $v$ at cut $i$,
in units of $z$. Write $\Phi(i)=\sum_v\phi_v(i)$ and
$\alpha_i=\Phi(i)/r$ for the charge per vertex. We want the charge
to absorb the change of mean. We also want the shares still held by
present vertices to be small. We mark the children where averaging
starts or ends, so that we need only one kind of move at a time.

\begin{lemma}[Correction profile]\label{lem:profile}
Mark at most $3r^3$ children in advance. Call both ends of $U$ and
both sides of marked children \emph{fixed cuts}. There is a nonnegative
profile independent of $f$, zero at fixed cuts and changing across
$B_i$ only on $B_i$, such that with the tests of Lemma~\ref{lem:gaps},
\begin{align}
 |x_{B_i}-x_U|&\lesssim b^{1/3}\alpha_i+r^{-1/4},
 &\norm{\phi(i+1)-\phi(i)}_1&\lesssim 1/b,\label{eq:drift}\\
 \norm{\phi(i)|_{B_i}}_4&\lesssim b^{-1/12},
 &\norm{\phi(i)}_\infty&\lesssim b^{-1/3}.\label{eq:subset}
\end{align}
\end{lemma}

Counting the $d=r^{4/5}/4$ possible absences separately gives
\begin{equation}\label{eq:total}
 \Phi(i)\lesssim d b^{-1/3}+r^{3/4}b^{-1/12}
 \lesssim r^{4/5}b^{-1/12}.
\end{equation}
In particular $0\le\alpha_i<1/2$ for large $b$. The point of
\eqref{eq:drift} is that for any bound $M\ge Cb^{1/3}$,
\[
            (1-\alpha_i)M+|x_{B_i}-x_U|\le M+O(r^{-1/4}).
\]
Thus reducing the bound by a fraction $\alpha_i$ covers the change
of mean up to $O(r^{-1/4})$. These errors sum along a path since
$1/4>1/5$ in \eqref{eq:sizes}.

\newpage
\subsection{The greedy construction}\label{sec:greedy}

\begin{proof}[Proof of Lemma~\ref{lem:profile}]
The clock $n_v(i)=\#\{j<i:v\in B_j\}$ advances only when $v$ appears.
Each gap at $v$ occupies a distinct integer value. Set aside those within $2r^2$ ticks of a fixed cut.
There are only $\poly(r)$ such gaps in all, so their sum at any cut
is $O(r^{2/3})$ by the example after Lemma~\ref{lem:gaps}.

\step{Sliding windows}
Visit the powers of two $b\le k\le r$ in decreasing order.
Put $s=k^2$. At each $v$ take all windows
\begin{equation}\label{eq:coverage}
        W_{v,a}=\{i:a\le n_v(i)<a+2s\},\qquad a\in\Z,
\end{equation}
containing a remaining gap at $v$. Give each weight $1/s$ and
write $p_{v,k}(i)$ for their total weight at $i$. Each clock value
lies in $2s$ intervals of length $2s$, so $p_{v,k}(i)\le2$ with
equality on each remaining gap. Keep the windows even after
removing gaps. Put
\begin{equation}\label{eq:profile}
                  \phi_v(i)=\sum_k k^{-1/3}p_{v,k}(i).
\end{equation}
No window meets a fixed cut. It can open or close only when $v$ appears.

\step{Removing gaps}
At $B_j$ call $v\in B_j$ eligible if it has a remaining gap within
$s$ ticks of $j$. Whenever $2k$ vertices are eligible, take one
such gap at each. Choose $k$ on the same side of $j$. If they
precede $j$, take the gap $G$ starting last. Otherwise take the
one ending first.

At each chosen vertex at least $s$ windows contain both its gap and
$j$, since their clock values differ by at most $s$. Each contains
\emph{all of $G$} by the choice of endpoint (Figure~\ref{fig:gaps}).
Assign $G$ to $s$ such windows per vertex, giving total weight $k$,
and remove it.
Repeat until every child has fewer than $2k$ eligible vertices.

\begin{figure}[ht]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(340,72)
\put(0,50){\makebox(28,10)[r]{$v_1$}}
\put(0,36){\makebox(28,10)[r]{$v_2$}}
\put(0,22){\makebox(28,10)[r]{$v_3$}}
\put(0,8){\makebox(28,10)[r]{$v_4$}}
\put(268,62){\makebox(20,10){$j$}}
\multiput(278,7)(0,4){14}{\color{navy!60}\rule{.6pt}{2pt}}
\newcommand{\drawinterval}[5]{%
  \put(#1,#2){\color{navy!60}\rule{#3pt}{1pt}}%
  \put(#1,#2){\color{navy!60}\rule[-2pt]{.8pt}{5pt}}%
  \put(#1,#2){\put(#3,0){\color{navy!60}\rule[-2pt]{.8pt}{5pt}}}%
  \put(#4,#2){\rule[-2.5pt]{#5pt}{6pt}}}
\color{navy!70}
\drawinterval{38}{55}{260}{83}{51}
\drawinterval{59}{41}{263}{109}{81}
\drawinterval{46}{27}{263}{143}{95}
\color{black}
\drawinterval{81}{13}{252}{170}{46}
\put(182,0){\makebox(22,10){$G$}}
\end{picture}
\caption{One window at each of four vertices, with the chosen gaps
shown as thick bars. The gap $G$ starts last. All four windows cover
$G$, even though the first gap ends before $G$ begins.}\label{fig:gaps}
\end{figure}

\step{Counting windows}
Only $O(k)$ vertices of $B_j$ have windows covering either adjacent
cut. Each had a gap within $2s$ ticks of $j$ at the start of this
scale. At the top scale $r<2k$. Otherwise they were eligible at the
end of scale $2k$ since $2s\le(2k)^2$, so there are fewer than $4k$.

On each clock at most one window opens and one closes per tick.
Hence the maximum share, present $\ell_4$ norm and $\ell_1$ change
at this scale are bounded respectively by
\[
  2k^{-1/3},\qquad O(k^{1/4-1/3}),\qquad O(k\cdot k^{-1/3}/s).
\]
Summing gives all three norm bounds.

\step{Change of mean}
A window can receive gaps at only $2s$ indices $j$, since its vertex
must appear. Each $j$ offers $O(k)$ vertices with at most $2s+1$
candidate gaps each. Thus Lemma~\ref{lem:gaps} applies. For the gaps
removed at this scale, $h_i\le p_i=\sum_v p_{v,k}(i)$ since the gaps
covering $i$ are at distinct vertices, each with window weight two. Their sum
is therefore bounded by $O(k^{-1/3}p_i)$, the contribution to
$\Phi(i)$ up to a constant.

Each surviving gap has $|y_G|\lesssim1$ and share $2b^{-1/3}$
throughout. Adding the gaps set aside, \eqref{eq:gaps} gives
$r|\delta_i|\lesssim r^{3/5}+r^{2/3}+b^{1/3}\Phi(i)$, proving
\eqref{eq:drift}.
\end{proof}

\newpage

\subsection{Transferring load along the edges}\label{sec:transfer}

Process active blocks from ancestors to descendants. At entry to $U$
put $W_U=x_U\one+Y_U$, where $Y_U$ is the vector of inherited
transfer loads. Use the same $W=W_U$ for every loan made by $U$.

For a window at $v$ opening across $B_j$ and closing across $B_l$,
let $v$ borrow from each $w\in B_j\cap B_l$ at $j$ and repay at $l$.
Both children contain $v$. In a profile window of share $q=k^{-1/3}/k^2$,
vertex $w$ lends $qW_w/r$. The payment from $v$ to itself cancels.

\begin{lemma}[Balancing the profile]\label{lem:balance}
On input $W=\one$, the net profile loans $H_i$ at cut $i$ vanish
at fixed cuts and satisfy
\begin{equation}\label{eq:balance}
             \norm{(H_i+\alpha_i\one)|_{B_i}}_4\lesssim b^{-1/12}.
\end{equation}
\end{lemma}
\begin{proof}
Receipts are at most $\phi(i)$ coordinatewise. If everyone lent,
each vertex would pay $\Phi(i)/r=\alpha_i$. Each window omits at
most $2d$ lenders, so the omitted payments have $\ell_4$ norm at
most $(2d)^{1/4}\alpha_i$. Apply \eqref{eq:subset} and \eqref{eq:total}.
\end{proof}

\begin{lemma}[Routing in edge order]\label{lem:route}
Let $S_i$ be the sum of absolute payments by $U$ across $B_i$,
including repayments. They can be routed with coefficients of
magnitude at most $2S_i$. The route skips deeper
active blocks $D$ and its partial load on $D$ at entry has $\ell_1$
norm at most $2S_i$. The same bound holds on a leaf just after its edge.
\end{lemma}
\begin{proof}
Scan $B_i$ in order, keeping edges joining different components.
Route each payment along its path in the resulting tree. The
coefficient bound follows from $w_e\ge1/2$. At entry to $D$ its
vertices already lie in one component by Lemma~\ref{lem:forest}
applied to its ordinary parent. Thus the scan skips $D$. Each path
meets this component in a segment, with load only at its ends.
The endpoints of a leaf also lie in one component just after its edge.
\end{proof}

\subsection{Averaging earlier transfers}\label{sec:average}

Skip the children marked in Lemma~\ref{lem:forest} when making
payments for $U$. In the remaining list mark the first and last
$r^2$ appearances of each $v$ (all if fewer than $2r^2$).
This gives at most $r+2r^3\le3r^3$ marks in all.
For each $v$ with at least $2r^2$ appearances in that list, match
the first $r^2$ to the last $r^2$ in order. Each match gives an averaging
window with loan $(W_w-W_v)/(4r^3)$ from each common vertex $w$
to $v$. With all partners present these $r^2$ windows move $v$
a quarter of the way to the mean.

Let $A_iW$ be $W$ plus the net effect of all loans open at cut $i$.
Averaging fixes constants, so
\begin{equation}\label{eq:transfer}
                     A_i\one=\one+H_i .
\end{equation}
Route both kinds of payments by Lemma~\ref{lem:route}. Ancestors
skip $U$ and all loans are repaid within $U$. Since $W$ is linear
in earlier inputs, the resulting matrix $T$ is strictly lower triangular
in block order.

\begin{lemma}[Pairwise averaging]\label{lem:avg}
Suppose, coordinatewise,
\begin{equation}\label{eq:spread}
               |W|\le M\one+e,\qquad e\ge0,\quad \norm e_4\le M .
\end{equation}
Then
\begin{equation}\label{eq:variation}
  S_i\lesssim M/b,\qquad S_i\lesssim M/r\quad\text{if $B_i$ is marked}.
\end{equation}
Even allowing any partial load $p$ with $\norm p_1\le2S_i$, we
have on $B_i$, for some $e'\ge0$,
\begin{equation}\label{eq:average}
  |A_i W+p|\le (1-\alpha_i+O(r^{-1/4}))M\one+e',
  \qquad \norm{e'}_4\le M .
\end{equation}
\end{lemma}
\begin{proof}
At most $r$ averaging windows change per child, each moving
$O(M/r^2)$ since $|W_v|\le2M$. Profile windows move $O(M/b)$ by
Section~\ref{sec:greedy} and nothing at marked children.

A pair exchanges load in at most $2r^2$ averaging windows.
Thus averaging adds at most $1/(2r)$ per off-diagonal entry and
leaves at least $1/2$ on the diagonal. Profile loans add at most
$\phi_v(i)/r$ to entry $(v,w)$ and subtract at most $\alpha_i<1/2$
from the diagonal. Hence $A_i$ is nonnegative with off-diagonal
entries $O(1/r)$. By \eqref{eq:transfer} and $\norm e_1\le r^{3/4}M$,
\[
  |(A_i W)_v|\le (1+H_i(v))M+(A_i)_{vv}e_v+O(r^{-1/4}M).
\]
If $B_i$ is marked then $H_i=0$, $\alpha_i=0$ and $(A_i)_{vv}\le1$.
Take $e'=e|_{B_i}$ since $\norm p_\infty\lesssim M/r$.

Otherwise every $v\in B_i$ has all $r^2$ averaging windows open,
each with at least $r-2d-1$ other lenders. Thus
$(A_i)_{vv}\le1-(r-2d-1)/(4r)\le7/8$ for large $b$.
Take $e'=7e/8+M|H_i+\alpha_i\one|+|p|$ on $B_i$.
By Lemma~\ref{lem:balance} and \eqref{eq:variation},
$\norm{e'}_4\le(7/8+O(b^{-1/12}+1/b))M\le M$.
\end{proof}

\subsection{Bounding the transfers}\label{sec:uniform}

\begin{lemma}[Uniform bounds]\label{lem:uniform}
Every active block and every leaf satisfies \eqref{eq:spread}
with $M=O(b^{1/3})$. At a leaf read the transfers just after its edge.
\end{lemma}
\begin{proof}
Suppose \eqref{eq:spread} holds at $U$ with $M\ge Cb^{1/3}$.
Follow a path through $B_i$ to the next active block $D$, taking the
leaf if there is none. By Lemma~\ref{lem:route},
\begin{equation}\label{eq:deviation}
 W_D=(A_i W_U+p)|_D+(x_D-x_U)\one,\qquad \norm p_1\le2S_i ,
\end{equation}
where $p$ is the partial load on $D$, extended by zero.
Since $|x_{B_i}-x_U|\le\alpha_i M+O(r^{-1/4})$ by \eqref{eq:drift},
the saving $\alpha_i M$ in \eqref{eq:average} lets us pass to $D$ with error $e'|_D$ and bound
\[
                 M_D=(1+O(r^{-1/4}))M+|x_D-x_{B_i}|.
\]
The product stays bounded since \eqref{eq:sizes} gives
$\sum_U |U|^{-1/4}\lesssim\sum_{j\ge0}2^{j(1/5-1/4)}<\infty$.
The additive terms and the initial stretch before any transfers
use disjoint steps. Ordinary steps cost $O(1)$ in total by
Lemma~\ref{lem:base}, and close steps below size $b$ cost $O(b^{1/5})$
by \eqref{eq:sizes} and \eqref{eq:gaps}. Thus starting with
$M=Cb^{1/3}$ suffices.
\end{proof}

\subsection{Completing the equal-weight proof}

There are two bounds to prove in \eqref{eq:equal}. We need a small
adjustment on each edge so that we can round to signs. We also need
a bound on the load accumulated at each vertex over an entire prefix.
To see the difference, consider a loan made before a block and repaid
after it. The loan contributes nothing to the adjustment on any edge
of the block, yet its effect on the two vertex loads persists throughout
the block. We will use Lemma~\ref{lem:uniform} twice, at the block
making a payment to bound the adjustment, and at a leaf to bound the
accumulated load.

\begin{proof}[Proof of Lemma~\ref{lem:equal}]
Index the edges in block order. Write the load just after edge $t$ as
\[
 \sum_{j\le t}\big(f_j+(Bf)_j\big)a_j
   =\underbrace{\sum_{j\le t}\big(f_j+(Lf)_j\big)a_j}_{X_t}
    +\underbrace{\sum_{j\le t}(Tf)_j a_j}_{Y_t}.
\]
Here $X_t$ is the base load from \eqref{eq:walk} and $Y_t$ is the
net load from all transfers so far. Both start at zero. We first
check that the adjustment on edge $t$ is determined by the earlier
inputs. We then prove the two bounds for every admissible input.

\step{What is known before an edge}
Fix the forest, the windows and the routing trees before choosing $f$.
Suppose the first edge of an active block $U$ has index $s+1$. Every edge
of $U$ adds opposite amounts to two vertices of $U$, so we can read
its base mean at entry. Hence the vector used for every loan of $U$ is
\[
        W_U=\left(\frac1{|U|}\sum_{v\in U}X_s(v)\right)\one
                   +Y_s|_U .
\]
Indeed, each active block that ended before $U$ has already repaid
all its loans. Only ancestors of $U$ can therefore contribute to
the inherited load $Y_s|_U$.

For example, if a profile window of share $q$ opens at $B_j$ and
closes at $B_l$, the amount $qW_U(w)/|U|$ lent by $w$ at $B_j$ is also the amount
returned at $B_l$. We use the value at entry even if the load at
$w$ has changed in the meantime. The same holds for the averaging
loans. Thus, given $X_s$ and $Y_s$, all payments by $U$ and their
routes are determined. The amounts are linear in $W_U$.

We can now induct on $t$. Suppose all earlier transfer coefficients
are linear in the inputs preceding their respective edges. Each
block using edge $t$ starts at a cut $s<t$. By induction $Y_s$ is
linear in $f_1,\ldots,f_s$, as is $X_s$ by \eqref{eq:walk}.
Thus each contribution to $(Tf)_t$ is linear in $f_1,\ldots,f_{t-1}$.
For $t=1$ we simply have $X_0=Y_0=0$.
Also $(Lf)_t=-\tau\ip{a_t}{X_{t-1}}$
by \eqref{eq:walk}. This proves strict lower triangularity of $B=L+T$
for arbitrary inputs.

\step{How much one edge carries}
Now fix an admissible input and let $D$ be the leaf consisting of
edge $t$. The active blocks containing this edge lie on the path
from the root to $D$. If there are none, $(Tf)_t=0$. Otherwise
let $U$ be the deepest such block and $B_i$ its child containing $D$.
By Lemma~\ref{lem:route}, every active ancestor of $U$ skips all
edges of $U$. Thus we need only count payments by $U$ across $B_i$.

A payment of amount $h$ whose tree path uses edge $t$ contributes
$\pm h/w_t$ to $(Tf)_t$, since one unit of coefficient moves $w_t$
units of load. The path uses the edge only once. Summing absolute
values over these payments and using $w_t\ge1/2$ gives
\[
 |(Tf)_t|\le \frac{S_i}{w_t}\le 2S_i
        \lesssim \frac{M}{b}\lesssim \frac{b^{1/3}}{b}=b^{-2/3}.
\]
Here Lemma~\ref{lem:uniform} gives \eqref{eq:spread} at $U$ with
$M=O(b^{1/3})$, so \eqref{eq:variation} applies to $S_i$.
There is no factor for the depth of $D$.

The first test is $T_2=L/\sqrt{2\tau}$. We combine the tests of
Lemmas~\ref{lem:base} and~\ref{lem:gaps} at each scale as in
Section~\ref{sec:means}, leaving $T_3$ unused. The polynomial bounds
in the construction of these tests have exponents independent of
$b$, so the constant in the estimate for $(Tf)_t$ is absolute.
Fix a power of two $b$ large enough that
$\norm{Tf}_\infty\le\eta/2$. By \eqref{eq:firsttest},
$\norm{Bf}_\infty\le\norm{Lf}_\infty+\norm{Tf}_\infty\le\eta$.

\step{Which transfers are present at the leaf}
Summing the bound on $(Tf)_t$ would give an estimate growing
with $t$. Instead, consider the loans still outstanding just after
edge $t$. If $D$ has no active ancestor, all loans made so far have
been repaid and $Y_t=0$. Otherwise, with $U$ and $B_i$ as above,
\[
  Y_t|_D=\big(Y_U+(A_iW_U-W_U)+p\big)|_D .
\]
Indeed, $Y_U$ is the load inherited at entry to $U$. It stays
unchanged by the ancestors throughout $U$, since their routes skip
$U$. The payments by $U$ in the children preceding $B_i$ leave
exactly $A_iW_U-W_U$ at the cut before $B_i$. The part of the
routing across $B_i$ completed through edge $t$ contributes $p$.
Any deeper active block encountered before $t$ has already ended
and repaid its loans, by the choice of $U$.

Using $Y_U=W_U-x_U\one$, we recover \eqref{eq:deviation} at the leaf
by adding $x_D\one$ to both sides. This gives
\[
       W_D=x_D\one+Y_t|_D=(A_iW_U+p)|_D+(x_D-x_U)\one .
\]

\step{From a leaf to its two endpoint loads}
Let $u,v$ be the ends of edge $t$. In either case
Lemma~\ref{lem:uniform} controls $W_D=x_D\one+Y_t|_D$.
The base mean $x_D$ is just $(X_t(u)+X_t(v))/2$.
We recover the actual load at $v$ by adding back the deviation
of its base load from this mean. Indeed,
\[
 \begin{aligned}
 (X_t+Y_t)(v)
   &=\big(x_D+Y_t(v)\big)+\big(X_t(v)-x_D\big)\\
   &=W_D(v)+\tfrac12\big(X_t(v)-X_t(u)\big).
 \end{aligned}
\]
On the last line $|W_D(v)|\le M+e_v\le M+\norm e_4\le 2M$
by \eqref{eq:spread} at the leaf, with $M=O(b^{1/3})$.
The second term is $O(1)$ by \eqref{eq:endpoints}. Interchanging $u$ and $v$ proves the same
bound at $u$. Since $b$ is now fixed, $2M+O(1)$ is bounded by
an absolute constant $K$.

\step{From incident edges to arbitrary prefixes}
Fix a vertex $v$ and list its incident edges as $t_1,\ldots,t_m$
in block order. This list is the same in the original order.
A prefix $P$ in either order contains the first $h$ edges of this
list for some $h$. If $h=0$ the load at $v$ is zero. Otherwise,
writing $c_j=f_j+(Bf)_j$ and keeping the block indices as edge labels, we have
\[
       \sum_{j\in P} c_j a_j(v)
        =\sum_{\ell=1}^h c_{t_\ell}a_{t_\ell}(v)
        =(X_{t_h}+Y_{t_h})(v).
\]
The right side is the load just after an incident edge, hence has
magnitude at most $K$. The edge $t_h$ may be different for each
vertex. This is enough because we bound the infinity norm one
coordinate at a time. We keep each $c_j$ on its edge throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equal}]
First suppose all weights lie in $[1/2,1]$. Lemma~\ref{lem:equal}
bounds the prefixes for every admissible $f$. It remains to choose
one for which the very same coefficients $c_i=f_i+(Bf)_i$ are signs.

\step{Choosing the inputs}
In block order, once $f_{<i}$ is given, the adjustment
$b_i=(Bf)_i=\sum_{j<i}B_{ij}f_j$ is fixed. To make $c_i$ odd
we need $f_i$ to belong to the translate $1-b_i+2\Z$. For instance,
if $b_i=1/200$, the two choices in $[-5/2,5/2]$ are
$-1-1/200$ and $1-1/200$. Adding back $b_i$ gives $-1$ and $1$.

Choosing either value arbitrarily could violate a test involving
several coordinates. This is where we use Lemma~\ref{lem:round}.
The functions $\xi_i(f_{<i})=1-\sum_{j<i}B_{ij}f_j$ are defined
on every input history, so we may prescribe them all in advance.
The lemma gives a single admissible $f$ satisfying
$f_i\in\xi_i(f_{<i})+2\Z$ for every $i$. Now \eqref{eq:round}
bounds $|f_i|$ and \eqref{eq:equal} bounds the adjustment, so
\[
       \varepsilon_i:=f_i+(Bf)_i\in 1+2\Z,\qquad
       |\varepsilon_i|\le 5/2+\eta<3 .
\]
Thus $\varepsilon_i\in\{-1,1\}$. Substituting these coefficients
directly into \eqref{eq:equal} gives the bound $K$ in the original
order. No further change to any coefficient is needed.

\step{Restoring the weights}
Return to the original indices. For each $j\ge0$ let
$I_j=\{i:2^{-j-1}<w_i\le2^{-j}\}$. Apply the preceding argument
separately to the vectors $2^j a_i$ with $i\in I_j$, in their
original relative order. Their weights lie in $(1/2,1]$.
For every $t$, the indices in $I_j$ with $i\le t$ form a prefix
of this list. Its load after undoing the scaling is at most
$2^{-j}K$ in infinity norm. Consequently
\[
 \left\|\sum_{i\le t}\varepsilon_i a_i\right\|_\infty
 \le \sum_{j\ge0}2^{-j}
 \left\|\sum_{\substack{i\le t\\i\in I_j}}\varepsilon_i\,2^j a_i\right\|_\infty
 \le \sum_{j\ge0}2^{-j}K=2K .
\]
Loops and zero columns may be given arbitrary signs.
\end{proof}

\clearpage
\section{Independent weights}\label{sec:independent}

To prove Theorem~\ref{thm:main} it suffices to treat columns of the form
\begin{equation}\label{eq:opposite}
   a_i=\alpha_i e_{u_i}-\beta_i e_{v_i},\qquad
   0<\alpha_i,\beta_i\le1,\qquad u_i\ne v_i .
\end{equation}
Discard zero columns and give each singleton a private second row
with entry one. Designate one end of each column positive and the
other negative. Split each row into two copies. Put entries of the
designated sign in the first copy and the remaining entries, negated,
in the second. Subtracting the second copy from the first recovers
the original row at a cost of at most a factor of two.

\subsection{When a fixed change of units suffices}\label{sec:fixed}

Suppose we can choose scales $\sigma(v)>0$ such that
\begin{equation}\label{eq:compatible}
     \alpha_i\sigma(u_i)=\beta_i\sigma(v_i)=M_i
                       \qquad\text{for every }i.
\end{equation}
Multiplying each row by its scale makes the two magnitudes equal.
To keep the bound independent of the range of the $M_i$, group the
edges by the power of two $s$ with $s\le M_i<2s$. Within each group
apply Theorem~\ref{thm:equal} in the original order with weights
$M_i/(2s)$. At $v$ we multiply the resulting load by $2s/\sigma(v)$
to return to the original units. Each prefix restricts to a prefix
of each group, and every group meeting $v$ has $s\le\sigma(v)$.
Thus the total cost at $v$ is at most the constant in
Theorem~\ref{thm:equal} times
\[
                    \sum_{s\le\sigma(v)}\frac{2s}{\sigma(v)}\le4,
\]
where the sum is over powers of two.

\step{Example}
The three columns $e_u-\tfrac12 e_v$, $e_v-\tfrac12 e_w$ and
$e_u-\tfrac14 e_w$ admit scales $1,2,4$ on $u,v,w$, respectively.
The scaled weights are $1,2,1$, so at $v$ the two groups have
multipliers $1$ and $2$.

\step{What can go wrong}
Already $(1,-1)$ and $(1,-1/2)$ require different ratios of the
same two scales. We will allow the scales to vary with time and
match just the smaller of the two scaled magnitudes on each edge.
We use the real coefficients $c_i=f_i+(Bf)_i$ of
Lemma~\ref{lem:equal} on the matched part. This leaves room to
subtract a small correction $d_i$ from the coefficient of the
\emph{whole} column before rounding.

\subsection{Making the adjustments in the original order}\label{sec:chronology}

The correction on an edge may use earlier coefficients from other
groups. We therefore need a common order.

\begin{lemma}[Original order]\label{lem:original}
For any partition of the edges in Lemma~\ref{lem:equal} into groups,
\eqref{eq:equal} holds separately in each group with one matrix $B$
strictly lower triangular in the original order and one admissible
family leaving $T_3$ free.
\end{lemma}
\begin{proof}
The base rule \eqref{eq:walk} uses only earlier incident edges.
For transfers, proceed down the forest. At entry to $U$ we can
compute $W_U=x_U\one+Y_U$ from the base coefficients and ancestor
transfers on $P_U$. By Lemma~\ref{lem:forest} and the choice of
marks in Section~\ref{sec:average}, all of $P_U$ precedes every
edge used by $U$ in the original order. Thus by induction every
payment depends only on earlier inputs.

Apply this construction in each group.
Combine the matrices on disjoint coordinates and stack the tests
at each index, extending by zeros. No row or column norm changes.
\end{proof}

\subsection{Two errors we can predict}\label{sec:errors}

Assume $n\ge1$, as the empty case is immediate. Fix scales
$\sigma_i(v)>0$ and set $\sigma_0=\sigma_1$. Write $a_i=m_i+r_i$,
where $m_i$ keeps the smaller scaled weight at both ends and $r_i$
is the remainder at the larger end. We will delay the \emph{whole}
load using one bound for both sources of error. Put $D=32K$ with
$K$ from Lemma~\ref{lem:equal}, and $\mu=4\eta$.

\begin{lemma}[Predictable errors]\label{lem:errors}
For any scales there are admissible tests, a strictly lower triangular
$B$ and vectors $g_i$ linear in $f_{<i}$ such that every admissible
input satisfies $\norm{Bf}_\infty\le\eta$ and, for $c_i=f_i+(Bf)_i$,
\begin{gather}
 \max_t\left\|\sum_{i\le t}(c_i a_i-g_i)\right\|_\infty\lesssim1,
                                                   \label{eq:boundedpart}\\
 |g_i(v)|\le b_i(v):=
 D\frac{|\sigma_i(v)-\sigma_{i-1}(v)|}{\max\{\sigma_i(v),\sigma_{i-1}(v)\}}
              +\mu|r_i(v)|.                       \label{eq:budget}
\end{gather}
\end{lemma}
\begin{proof}
The split in the original units is
\begin{equation}\label{eq:split}
 M_i=\min\{\alpha_i\sigma_i(u_i),\beta_i\sigma_i(v_i)\},\qquad
 m_i=M_i\left(\frac{e_{u_i}}{\sigma_i(u_i)}
                    -\frac{e_{v_i}}{\sigma_i(v_i)}\right).
\end{equation}
As in Section~\ref{sec:fixed}, group edges by the power of two $s_i$
with $s_i\le M_i<2s_i$. Apply Lemma~\ref{lem:original} to these groups
with weights $w_i=M_i/(2s_i)$.

\step{Averaging the group loads}
Fix a row $v$ and write $x_i=\sigma_i(v)$. For each power of two $s$,
let $G_t$ be constant on $(s/2,s]$, equal to the load at $v$ in
group $s$ through time $t$ with coefficients $c_i$. By \eqref{eq:equal},
$|G_t(y)|\le K$ for all $y>0$. Take four times the average
\[
                  Z_t(x)=\frac4x\int_0^x G_t(y)\,dy .
\]
When $v$ meets edge $i$, $x_i\ge M_i\ge s_i$, so the average
includes the whole interval $(s_i/2,s_i]$. Its multiplier $4(s_i/2)/x_i$ converts $w_i$ back
to $M_i/x_i$. Thus for every $i$,
\[
           c_i m_i(v)= Z_i(x_i)-Z_{i-1}(x_i).
\]
These differences telescope except for changes of scale. For $x\le y$,
only a fraction $1-x/y$ of the longer average is new, so
$|Z_t(x)-Z_t(y)|\le8K(1-x/y)$. The two boundary terms cost at most
$8K$ in total. Since $8K=D/4$ and $|(Bf)_i|\le\mu/4$, adding the
remainder gives, for any interval $I$ with $b(I)=\sum_{i\in I}b_i(v)$,
\begin{equation}\label{eq:gamma}
 \left|\sum_{i\in I}c_i a_i(v)\right|
 \le 8K+\tfrac14 b(I)+\left|\sum_{i\in I}r_i(v)f_i\right|.
\end{equation}

\step{Delaying the whole load}
At each row, end a block $I$ as soon as $b(I)$ reaches a large
absolute constant $H\ge D+\mu$. Since $b_i(v)\le D+\mu$, every
block has $b(I)\le2H$. Put one test $\sum_{i\in I}r_i(v)f_i/\sqrt{2H/\mu}$
per block in the unused $T_3$. Its row norm is at most one since
$\sum_{i\in I}r_i(v)^2\le\sum_{i\in I}|r_i(v)|\le2H/\mu$.
Each column occurs at most once by \eqref{eq:split}. By \eqref{eq:gamma},
the load $E_I=\sum_{i\in I}c_i a_i(v)$ satisfies
\[
       |E_I|\le 8K+H/2+A_0\sqrt{(2H/\mu)\log 3}\le H
\]
for $H$ large enough. For a partial block, \eqref{eq:gamma} still
gives a constant bound since $\sum_{i\in I}|r_i(v)f_i|\le5H/\mu$.

Spread each load over the next block in proportion to $b_i(v)$.
For $i\in I$, writing $I^-$ for the preceding block and taking
$E_{I^-}=0$ on the first, set
\begin{equation}\label{eq:delay}
              g_i(v)=\frac{b_i(v)}{\max\{H,b(I)\}}E_{I^-}.
\end{equation}
This is predictable, linear and bounded by $b_i(v)$. Each block
reaching $H$ accounts for the entire preceding load. Thus at every
cut only the current partial load and a fraction of the preceding
load remain, proving \eqref{eq:boundedpart}.
\end{proof}

\subsection{Correcting the errors one edge at a time}\label{sec:bounds}

To turn \eqref{eq:boundedpart} into a prefix bound for $(c_i-d_i)a_i$,
we need to keep $Y_t=\sum_{i\le t}(g_i-d_i a_i)$ bounded. We can
plan the bounds before seeing any inputs.

\begin{lemma}[Proportional correction]\label{lem:correct}
Suppose $|g_i|\le b_i$ coordinatewise. If vectors $P_0,\ldots,P_n\ge0$ and
scalars $p_i$ satisfy
\begin{equation}\label{eq:plan}
               P_{i-1}+b_i\le P_i+p_i a_i ,
\end{equation}
we can choose $d_i$ linearly in $g_1,\ldots,g_i$ so that
$|d_i|\le |p_i|$ and $|Y_i|\le P_i$.
\end{lemma}
\begin{proof}
Start with $Y_0=0$. By induction $X=Y_{i-1}+g_i$ satisfies
$|X|\le P_i+p_i a_i$. Take $d_i=0$ if $p_i=0$. Otherwise let $u$
be the unique positive coordinate of $p_i a_i$ and take
\begin{equation}\label{eq:proportional}
        d_i=\lambda p_i,\qquad
        \lambda=\frac{X(u)}{P_i(u)+p_i a_i(u)}\in[-1,1].
\end{equation}
Then $Y_i=X-d_i a_i$ equals $\lambda P_i(u)$ at $u$.
Everywhere else $p_i a_i\le0$, so $|Y_i|\le |X|+|p_i a_i|\le P_i$.
\end{proof}

\subsection{Choosing the scales and the transfers together}\label{sec:scale}

We adapt the simultaneous scaling of endpoint labels
in~\cite[\S3.3, p.~14]{flow}, choosing the scales and transfers
together. Weight each cost $b_i(v)$ by $\sigma_i(v)$.
In the first term of \eqref{eq:budget} the denominator
is at least $\sigma_i(v)$. In the second,
$\ip{\sigma_i}{|r_i|}=|\ip{\sigma_i}{a_i}|$ since $r_i$ has at most
one nonzero entry and $\ip{\sigma_i}{m_i}=0$. Thus
\begin{equation}\label{eq:scale}
 \sum_i\ip{\sigma_i}{b_i}
 \le D\sum_{i<n}\norm{\sigma_i-\sigma_{i+1}}_1
       +\mu\sum_i|\ip{\sigma_i}{a_i}|.
\end{equation}

\begin{lemma}[Rescaling with transfers]\label{lem:scale}
There are positive scales and a plan \eqref{eq:plan} for
\eqref{eq:budget} with $0\le P_i(v)\le2D+1$ and $|p_i|\le\mu$.
\end{lemma}
\begin{proof}
Write $P_i(v)=D+Q_i(v)+i/n$, with $Q_0=Q_n=0$ and $|Q_i(v)|\le D$.
The shift $D$ keeps $P_i$ nonnegative. The term $i/n$ allows an
uncovered cost of $1/n$ per step, so it suffices to achieve
\[
              F_i:=b_i+Q_{i-1}-Q_i-p_i a_i\le \tfrac1n\one .
\]
Allow $1\le\sigma_i(v)\le1+n^2$ and $|p_i|\le\mu$. Raise the scale
where $F_i(v)>0$ and choose $Q_i,p_i$ to cover the two
terms in \eqref{eq:scale}. To do both at once, make the updates
\begin{equation}\label{eq:q}
 \sigma_i\gets\sigma_i+F_i,\qquad
 Q_i\gets Q_i+\sigma_i-\sigma_{i+1}\ (i<n),\qquad
 p_i\gets p_i+\ip{\sigma_i}{a_i},
\end{equation}
clipping each coordinate to its interval. Since $b_i$ depends
continuously on the scales, Brouwer's theorem gives a fixed point.

A positive increment now forces the upper endpoint and a negative
one the lower. Thus $Q_i,p_i$ cover the right side of \eqref{eq:scale}
exactly. Summing by parts,
\[
 \sum_i\ip{\sigma_i}{F_i}
 =\sum_i\ip{\sigma_i}{b_i}
  -\sum_{i<n}\ip{Q_i}{\sigma_i-\sigma_{i+1}}
  -\sum_i p_i\ip{\sigma_i}{a_i}\le0 .
\]
Likewise $\sigma_i(v)$ is $1+n^2$ for $F_i(v)>0$ and $1$ for
$F_i(v)<0$. Hence
\[
 n^2\sum_{i,v}\max\{F_i(v),0\}
 =\sum_i\ip{\sigma_i-\one}{F_i}
 \le -\sum_i\ip{\one}{F_i}
 \le \sum_i p_i(\alpha_i-\beta_i)\le n\mu ,
\]
since the $Q_i$ telescope and $b_i\ge0$. Thus $F_i(v)\le\mu/n\le1/n$
everywhere.
\end{proof}

\subsection{Completing the proof}\label{sec:combine}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Work first with the columns in \eqref{eq:opposite}. We want to
subtract $d_i$ from $c_i=f_i+(Bf)_i$ so that $d_i a_i$ accounts
for the load $g_i$ delayed in Section~\ref{sec:errors}. We only
need the two loads to agree up to a bounded error on every prefix.

\step{Fixing the corrections before rounding}
Choose the scales and the plan $(P_i,p_i)$ together by
Lemma~\ref{lem:scale}. With these scales, Lemma~\ref{lem:errors}
gives the tests, the matrix $B$ and the linear forms $g_i$.
The key point is that the bounds $b_i$ on $g_i$ are precisely the
ones for which the plan satisfies \eqref{eq:plan}. Thus we can
use the rule of Lemma~\ref{lem:correct} with this same plan for
every admissible input.

Indeed, start with $Y_0=0$. Given $f_{<i}$, we know both $Y_{i-1}$
and $g_i$, so we can apply \eqref{eq:proportional} to
$X=Y_{i-1}+g_i$ (taking $d_i=0$ if $p_i=0$) and set
$Y_i=X-d_i a_i$. This defines $d_i$ on every input history.
For admissible inputs the two lemmas give
\[
    |d_i|\le |p_i|\le\mu,\qquad
    |Y_t|=\left|\sum_{i\le t}(g_i-d_i a_i)\right|
       \le P_t\le (2D+1)\one
\]
coordinatewise. In particular, although $d_i$ uses the current
$g_i$, it uses no part of $f_i$.

\step{Rounding and bounding the prefixes}
Since $B$ is strictly lower triangular in the original order,
$(Bf)_i$ is also known from $f_{<i}$. We may therefore apply
Lemma~\ref{lem:round} to the tests above with
\[
             \xi_i(f_{<i})=1-(Bf)_i+d_i .
\]
It gives a single admissible input $f$ for which
$f_i-\xi_i(f_{<i})\in2\Z$ for all $i$. Hence
\[
    \varepsilon_i:=c_i-d_i
       =1+\bigl(f_i-\xi_i(f_{<i})\bigr)\in1+2\Z .
\]
By \eqref{eq:round} and the bounds on the two adjustments,
$|\varepsilon_i|\le5/2+\eta+\mu<3$, so each $\varepsilon_i$ is a sign.

For any $t$, adding and subtracting the delayed load gives
\[
 \sum_{i\le t}\varepsilon_i a_i
   =\sum_{i\le t}(c_i a_i-g_i)
      +\sum_{i\le t}(g_i-d_i a_i).
\]
The first sum has bounded infinity norm by \eqref{eq:boundedpart}.
The second is $Y_t$, whose infinity norm is at most $2D+1$.
Both bounds are uniform in $t$. Finally, each original row is the
difference of its two copies, so the triangle inequality costs at
most a factor of two. Dropping the private rows and assigning
arbitrary signs to zero columns now gives \eqref{eq:main}.
\end{proof}

\clearpage
\section{Weighted edge orientations above two}\label{sec:lower}

In the unit-weight case we paired consecutive edges so that their
contributions would cancel. We now use the same idea to force a large
load. If two parallel edges of weights $15$ and $16$ point in opposite
directions, their combined contribution at either endpoint is $+1$
or $-1$. We will force a sequence of such pairs to increase the load
at a single vertex by one each time.

We use integer weights between $1$ and $16$. Call an orientation
\emph{feasible} if every load stays in $[-32,32]$ throughout the edge
list. It suffices to construct a list with no feasible orientation,
since we can then divide the weights by $16$.

\subsection{Forcing opposite directions}\label{sec:oppositepairs}

Suppose the two parallel edges join $P$ to a new vertex $X$. If they
point the same way, they leave $X$ with load $31$ or $-31$. To rule
this out, we append further edges at $X$.

More generally, a \emph{test for the bound $b$ at $X$} is a list of
edges on $X$ and new vertices with the following property. If $X$
starts with an integer load of magnitude greater than $b$ and the
new vertices start at zero, no orientation of the list is feasible.
Each copy uses its own new vertices. We fix all edge lists before
choosing any orientations.

\begin{lemma}\label{lem:high}
There is a test for the bound $30$ at a single vertex.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:lower} assuming Lemma~\ref{lem:high}]
We first use the test at $X$ to obtain a stronger test at $P$.
The key observation is that once the load at $P$ exceeds $17$, even
the lighter edge of a pair would take it past $32$ if directed into $P$.

\step{A test for the bound $17$}
Repeat the following operation fifteen times.
\begin{quote}
Join $P$ to a new vertex $X$ by edges of weights $15$ and $16$, in
that order. Append the test of Lemma~\ref{lem:high} at $X$.
\end{quote}
If $P$ starts at $18$ or more, the first edge must point away from
$P$. The second must point back to $P$, since otherwise $X$ would
enter its test at $31$. The test itself never touches $P$, so each
repetition increases its load by one. Fifteen repetitions
would take it to at least $33$. Reversing all directions gives the
same conclusion for initial loads at most $-18$.

\step{Starting from zero}
Take a star with center $P$ and leaves $O,U,V,W$, allowing parallel
edges. Use the following order, then append a test for the bound $17$
at each of $U,V,W,P$, in that order.
\[
\begin{array}{c|c|ccc|ccc}
 \text{Leaf}&O&U&V&W&U&V&W\\ \hline
 \text{Weight}&16&14&11&14&16&13&16
\end{array}
\]
Suppose there is a feasible orientation. By symmetry $P$ receives
$16$ from $O$. Since the tests use disjoint sets of vertices, all four loads have
magnitude at most $17$ at the end of the table. Thus the two edges at
each of $U,V,W$ point in opposite directions, since their weights sum
to more than $17$.

Let $a,b,c\in\{-1,1\}$ be the signs of the first contributions to
$P$ from $U,V,W$, respectively. The two edges at $U$ contribute $14a-16a=-2a$ in total, and
similarly for $V,W$. Hence $16-2(a+b+c)\le17$, so $a+b+c\ge1$.
This forces a large load $L$ at $P$ after the first four edges.
\[
 L=16+14a+11b+14c=16+14(a+b+c)-3b\ge27 .
\]
The loads one step earlier and one step later are $L-14c$ and
$L-16a$. Both are at most $32$, so $c=a=1$. But then
$L\ge16+14-11+14=33$, a contradiction.
\end{proof}

\newpage
\subsection{Constructing the test for 30}\label{sec:thirty}

\step{Testing a sum}
For any set $S$ of $s\ge1$ vertices we can test that its total load
has magnitude at most $31+s$. We use only edges within $S$, so the
total stays fixed throughout the test.

For $s=1$ this is automatic. Otherwise join $u\in S$ to another vertex
of $S$ by fifteen pairs $16,15$ and a final $16$. Test $S\setminus\{u\}$
recursively before the first edge and after each edge.

If the total is at least $32+s$, the other $s-1$ vertices carry
at most $31+(s-1)$ at each test. Thus $u$ must stay in $[2,32]$.
Two successive edges in the same direction change its load by $31$.
Alternating directions give a net change of
$\pm(16\cdot16-15\cdot15)=\pm31$. Neither is possible. Reversing
all edges rules out totals at most $-32-s$.

\begin{proof}[Proof of Lemma~\ref{lem:high}]
We will force $X$ to gain one if it starts at $31$ or $32$.
Two copies in succession then suffice, since reversing all edges
handles negative starting loads.

\step{Choosing the weights}
We want $X$ to send out $15$ and receive $16$. If it sends out the
$16$ as well, we want two new vertices $A,B$ to end up with total
load $34$, one more than their test allows.

How can we get $34$? Start with $16+16$ and split the first $16$
between $A$ and $B$. To gain the extra two, let $A$ send $14$ and
receive $16$. Give $A$ an initial $3$, just enough to prevent it
from receiving both edges. This leaves $13+16$ for $B$. The $3$
comes from $X$, leaving $15-3=12$ for $X$ to send later.

How can we force $B$ to receive both edges? Give them a common
endpoint $Y$ and precede each $YB$ by an edge $YC$ of the same weight.
If $Y$ starts and ends a pair near $-32$, it must receive first and
send second. We use two edges to set the starting load at $Y$ and
then let $Y$ interact with $B$, $A$ and $X$ in turn. All vertices
except $X$ are new.
\[
\begin{array}{c|c|cc|cc|cc|cc|cc}
 \text{Edge}&XA&YF&YE&YC&YB&YC&YB&YA&YA&YX&YX\\
 \text{Weight}&3&9&16&13&13&16&16&14&16&12&16
\end{array}
\]
Test the sums on $AB,ABC,EY,ABCEY$ in order, writing $AB$ for
$\{A,B\}$ and so on. The sets are nested or disjoint, so each test
preserves all later sums. All bounds apply just after the eleven edges.

\step{Why the last edge points into $X$}
The first two edges at $X$ must point out, since $31-3+12>32$.
Suppose the last does too. The new vertices then have total load
$31$. Thus $F$ receives $9$, since otherwise $ABCEY$ has total
$31+9>36$.

Write $p,q$ for the loads at $Y$ after the pairs of $13$'s and $16$'s,
and $y$ for its load before the tests. Since $A$ cannot receive both
edges from $Y$, we have $y\ge q-2+28$, so $q\le6$. We chose the
weight $9$ on $YF$ to put the larger starting load $16-9=7$ just
above this cutoff. From the other starting load, $-25$, gaining $32$
would bring $Y$ back to $7$, which is again too high.

The first pair changes the load by $0$ or $\pm26$, giving
$p\in\{-25,1\}$ from $-25$ and $p\in\{7,-19\}$ from $7$. The
second pair changes it by $0$ or $\pm32$. We rule out both positive values of $p$.

\emph{If $p=1$,} then $Y$ started the pairs at $-25$, so $E$
received $16$. The test on $EY$ gives $y\le17$, whence $q\le-9$.
Thus $q=-31$. Now $Y$ must receive both edges from $A$, going to
$-17$ and then $-1$. This gives $y=27$, a contradiction.

In all remaining cases $q=-25$ or $-19$, since $q\le6$.
Thus $Y$ must receive $14$ from $A$ and then send $16$ back.
Indeed, $q-14<-32$ and $q+14+16+28>32$. This leaves $A$ at $5$.

\emph{If $p=7$,} then $q=-25$. The two $13$'s cancel in the
total on $B,C$, while both $16$'s go from $Y$ to $B,C$.
Thus $ABC$ has total $5+32=37$, exceeding its bound of $34$.

Thus $p=q=-25$ or $p=q=-19$. In the first case $Y$ must receive
$13$ and then send $13$. In the second it sends both. Either way $B$
receives $13$. Since $p-16<-32$ and $q=p$, $Y$ must receive $16$
from $C$ and send $16$ to $B$. Thus $AB$ has total $5+13+16=34>33$,
a contradiction.
\end{proof}

\clearpage
\appendix
\section{Triangular rounding}\label{sec:cover}

To prove Lemma~\ref{lem:round}, let $D$ be the convex set of inputs
satisfying the tests. We seek $f\in D$ with small coordinates and
$f_i\in\xi_i(f_{<i})+2\Z$ for every $i$. For example, the first
two conditions might be
\[
                f_1\in 1+2\Z,\qquad f_2\in 1-c f_1+2\Z .
\]
Once $f_1$ is fixed, any closed interval of length two for $f_2$
contains a suitable choice, whatever $c$ is. The difficulty is that
the tests can couple all the coordinates. Fixing $f_1$ carelessly
could leave very little room for $f_2$.

We will choose $f$ as the mean of a random point in $D$. Convexity
then takes care of all the tests at once. To adjust the mean of one
coordinate, it suffices to find two choices for that coordinate on
a large enough fraction of the outcomes.

\subsection{Finding two choices by sorting translates}

Two probability densities $p,q$ have total variation distance
$\TV(p,q)=\tfrac12\int |p-q|=1-\int\min(p,q)$. Small distance means
large overlap. We use the splitting idea
of Karingula and Lovett~\cite[\S3]{KL} and the directional total
variation approach of Guo, Fang and Lu~\cite{GFL}.

\begin{theorem}[Rounding by coordinate shifts]\label{thm:sort}
Let $p$ be a compactly supported probability density on $\R^n$, zero
outside a closed convex set $D$, with mean $\mu$. Suppose
\begin{equation}
              \TV\big(p,p(\cdot-5e_j)\big)\le1/5
               \qquad (1\le j\le n). \label{eq:overlap}
\end{equation}
For any functions $\xi_j:\R^{j-1}\to\R$ there is $f\in D$ with
\[
      f_j\in\xi_j(f_{<j})+2\Z\quad(1\le j\le n),\qquad
      \norm{f-\mu}_\infty\le5/2.
\]
\end{theorem}

\begin{proof}
Put $a=5/2$. We will arrange two choices $t_j-a$ and $t_j+a$ on at
least $2/5$ of the outcomes. Moving that fraction of the mass from
the lower choice to the upper one changes the mean by at least
$5\cdot(2/5)=2$.

We need to make these choices in order $1,\ldots,n$. We prepare
them in reverse order, so that when we choose the first coordinate we
already know which outcomes allow both choices at each later step.

\step{Record where both choices work}
Start with density $p$. At step $j=n,\ldots,1$ let $q$ be the current
density, including any bits $b_{j+1},\ldots,b_n$ recorded so far.
For each fixed value of these bits and $t\in\R^n$, put
\[
                 q_-(t)=q(t-ae_j),\qquad q_+(t)=q(t+ae_j).
\]
When both values are positive, the smaller one measures how much
mass is available whichever shift we choose. Record this part by a
bit $b_j=1$. More precisely, set
\[
 q_{\rm new}(t,0)=\tfrac12\max\{q_-(t),q_+(t)\},\qquad
 q_{\rm new}(t,1)=\tfrac12\min\{q_-(t),q_+(t)\}.
\]
On an outcome with $b_j=1$, both shifts lead back to points of
positive density under $q$. With $b_j=0$ at least one does. Summing
over $b_j$ averages the opposite translates, so this step preserves
total mass, the mean of the real coordinates and the joint law of
all previously recorded bits.

\step{Why enough choices survive}
Sorting two pairs of numbers cannot increase the sum of the absolute
differences between corresponding entries. Indeed, for $u\le v$ the
function $x\mapsto |x-u|-|x-v|$ is nondecreasing, so matching smaller
to smaller and larger to larger minimizes that sum.

Apply this to the pairs at $t$ and $t-5e_i$ for $i<j$. Integrate
over $t$ and sum over the old bits. Each translate contributes half
the old distance, so sorting preserves the bound \eqref{eq:overlap}
for every remaining coordinate. Thus when we reach coordinate $j$,
\begin{equation}
 \Pr(b_j=1)=\tfrac12\int\min(q_-,q_+)
    =\tfrac12\big(1-\TV(q,q(\cdot-5e_j))\big)\ge2/5 ,
 \label{eq:free}
\end{equation}
where the integral includes the sum over the old bits.

\step{Choose the means in forward order}
Draw $(T,b_1,\ldots,b_n)$ from the final density. Undo the steps in
order $1,\ldots,n$. At each step we need only return to a point of
positive density at the preceding stage. We are free to change the
probabilities of those points.

At step $j$ shift the current point by $+ae_j$ or $-ae_j$ and discard
$b_j$. If $b_j=0$, use the plus sign whenever it leads back to positive
density, and the minus sign otherwise. If $b_j=1$, both signs work.
On these outcomes use the plus sign with a common probability
$\theta\in[0,1]$, using fresh randomness.

Although the joint law can change, every earlier shift leaves
$T_j$ and $b_j$ unchanged on each outcome. The mean before
this shift is therefore $\mu_j$. As $\theta$ runs from zero to one,
the new mean ranges over a closed interval of length
$2a\Pr(b_j=1)\ge2$ inside $[\mu_j-a,\mu_j+a]$. If the means already
chosen are $f_1,\ldots,f_{j-1}$, we can choose $\theta$ so that the
new mean $f_j$ satisfies
\[
                    f_j\in\xi_j(f_{<j})+2\Z .
\]
The functions are evaluated only on the already chosen numerical
means. No measurability assumption on them is needed. Later shifts
leave the first $j$ coordinates unchanged. At the end the random
point lies in $D$ almost surely, so its mean $f$ belongs to $D$
and has all the required properties.
\end{proof}

\subsection{A density on the test strips}\label{sec:density}

\begin{proof}[Proof of Lemma~\ref{lem:round}]
Write $Y_v=\ip vx$ for a row $v$ of $T_s$ and put
$A_s=A\sqrt{\log s}$. Let $D$ be the intersection of the strips
$|Y_v|\le A_s$. Add the identity matrix at a fresh index to make $D$
compact. This preserves admissibility.

We will construct an even density $p=g^2$ supported on $D$.
For $a=5/2$ put $g_\pm(x)=g(x\pm ae_j)$. Since $\norm{g_\pm}_2=1$,
Cauchy--Schwarz gives
\[
 \TV\big(p,p(\cdot-5e_j)\big)
 \le \tfrac12\norm{g_+-g_-}_2\norm{g_++g_-}_2
 =\sqrt{1-\left(\int g_+g_-\right)^2}.
\]
Thus it suffices to make the overlap $\int g_+g_-$ at least $0.99$
for each $j$. We estimate the loss of overlap one strip at a time.

\step{The cutoff}
Take $\sigma$ large and then $A$ large in terms of $\sigma$. Set
\[
 \psi(t)=\big[1-4(|t|-1/2)_+^2\big]_+,\qquad
 g(x)=c\,e^{-\norm x_2^2/(4\sigma^2)}
            \prod_{s,\,v\text{ row of }T_s}\psi(Y_v/A_s),
\]
where $c$ normalizes $\int g^2=1$. For $|h|\le1/4$,
\[
 0\le\psi(t)^2-\psi(t-h)\psi(t+h)
       \lesssim h^2\,\one_{\{|t|\ge1/4\}} .
\]
Indeed $\psi$ is nonnegative and concave on its support, hence
log-concave. Inside $[-1,1]$ its derivative is Lipschitz, so the
linear terms in the product cancel. If a shift leaves the support,
$\psi(t)=O(|h|)$. For $|t|<1/4$ all three factors are one.

\step{The cost of one strip}
Remove the factor $\psi(Y_v/A_s)^2$ from $p$ and renormalize.
Under the resulting probability law,
\[
             \Pr_{-v}(|Y_v|\ge u)\le 2e^{-u^2/(2\sigma^2)}
             \qquad (u\ge0).
\]
To see this, let $H$ be the product of the remaining squared cutoffs.
The function
\[
               J(z)=\int e^{-\norm{x-z}_2^2/(2\sigma^2)}H(x)\,dx
\]
is even and log-concave by Pr\'ekopa's theorem~\cite{Prekopa},
since the integrand is jointly log-concave. Thus $J(z)\le J(0)$.
Completing the square gives
\[
 \E_{-v}e^{tY_v}=e^{\sigma^2t^2\norm v_2^2/2}
                 \frac{J(\sigma^2tv)}{J(0)}
              \le e^{\sigma^2t^2/2},
\]
which proves the tail bound. In particular
$\E_{-v}\psi(Y_v/A_s)^2\ge1/2$ for our choice of $A$.

\step{Adding the losses}
The Gaussian factors in $g_+g_-$ give an extra multiplier
$e^{-a^2/(2\sigma^2)}$. For row $v$ the cutoff pair has arguments
$Y_v/A_s\pm h$, where $h=av_j/A_s$ satisfies $|h|\le1/4$.
Replace the pairs by the unshifted squares one at a time. All other
pairs are bounded above by their unshifted squares. After taking out
the Gaussian multiplier, the increase in the integral for this row
is therefore at most
\[
 C h^2\,\frac{\Pr_{-v}(|Y_v|\ge A_s/4)}
                {\E_{-v}\psi(Y_v/A_s)^2}
 \lesssim \frac{a^2v_j^2}{A_s^2}e^{-A_s^2/(32\sigma^2)}.
\]
Using $\sum_{v\text{ row of }T_s} v_j^2\le s^2$ and summing gives
\[
 \int g_+g_-\ge e^{-a^2/(2\sigma^2)}
    \left(1-C\sum_{s\ge2}\frac{a^2s^2}{A_s^2}
                  e^{-A_s^2/(32\sigma^2)}\right).
\]
The exponential in the series is $s^{-A^2/(32\sigma^2)}$.
Choose $\sigma$ and then $A$ so that the lower bound is at least
$0.99$. This gives \eqref{eq:overlap}. The density is even, so
Theorem~\ref{thm:sort} gives $f\in D$ satisfying the congruences
and $\norm f_\infty\le5/2$. This proves \eqref{eq:round}.
\end{proof}

\end{document}